\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,graphicx}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH,pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\HH}{\mathbb H}
\newcommand{\PP}{\mathbb P^1}
\newcommand{\cur}{\mathcal C}

\newcommand{\orb}{\Gamma}
\newcommand{\key}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\title[Spherical Triangles in Riemann's Lectures]{Three-Fifths of the Spherical Triangles Admitted\\ by a Criterion in Riemann's Lectures Do Not Exist}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026\qquad DOI\enspace\href{https://doi.org/10.5281/zenodo.25794777}{10.5281/zenodo.25794777}}
\begin{document}
\begin{abstract}
The 1902 edition of Riemann's lectures on hypergeometric functions contains a spherical triangle criterion that fails on three-fifths of the angle space it admits. One admissible triple would require a side whose cosine is five. We show that this failure has an unexpected analytic consequence. Throughout the interior of the exceptional region, and nowhere else in the open angle cube, the accumulation sets of the continued zeros of all nonzero solutions intersect in a real-analytic Jordan curve. We derive its equation and prove that its local geometry at three suitably chosen points on any arc determines the entire normalized hypergeometric equation.
\end{abstract}
\maketitle

\section{The curve and the equation}
A branch of a nonzero solution has isolated zeros at ordinary points. If the path of continuation may vary, where can the zeros accumulate? We ask which accumulation points are common to every solution and how much of the differential equation they determine.

Let $\lambda,\mu,\nu\in(0,1)$ be the exponent differences at $0,1,\infty$, respectively.
Write $F={}_2F_1$ and put $X=\PP(\C)\setminus\{0,1,\infty\}$. Consider
\begin{equation}\label{gauss}
 x(1-x)y''+[c-(a+b+1)x]y'-ab\,y=0,
 \quad a=\frac{1-\lambda-\mu-\nu}{2},\quad b=a+\nu,\quad c=1-\lambda.
\end{equation}
For a nonzero solution germ $y$ at a fixed ordinary point let $Z_y$ be the set of $x\in X$ at which some continuation of $y$ vanishes. Repeated visits to one point count once. Write $Z_y'$ for the set of accumulation points in $X$. A permutation of the singularities transports the family of zero sets by the corresponding M\"obius map. Indeed, after the change of variable one shifts the smaller exponents at the finite singularities to zero by multiplying by powers of $x$ and $1-x$. These factors never vanish on $X$, and the exponent differences then determine \eqref{gauss} by the three-singularity normal form \cite[\S\S15.10--11]{dlmf}. 

Our main result is local. Whenever the common set is a Jordan curve, we can prescribe any three infinite subsets of it, select one point from each and recover the labelled triple from third-order data there (Theorem~\ref{local}). Even a short arc suffices. The coordinate $x$ and the three marked punctures are fixed. Multiplication of all solutions by a nowhere-zero factor preserves zeros, so the normalization in \eqref{gauss} matters.

\key{The angle range.}
Put $\tau=\lambda+\mu+\nu$ and $m=\min(\lambda,\mu,\nu)$. The classical criterion for a nondegenerate spherical triangle with angles $\pi\lambda,\pi\mu,\pi\nu$ is
\begin{equation}\label{criterion}
 1<\tau<1+2m
\end{equation}
by polar duality \cite[Lemma 2.3.2]{beukers}, \cite[Theorem A]{eg}. In the range $\tau>1+2m$, put the smallest difference at zero by permuting the punctures. Then
\begin{equation}\label{range}
 0<\lambda,\mu,\nu<1,\qquad \mu+\nu>1+\lambda .
\end{equation}

\begin{thm}\label{main}
Under \eqref{range} the set $\cur=\bigcap_{y\ne0}Z_y'$ is a conjugation-invariant real-analytic Jordan curve separating $0$ from $1,\infty$. Every $Z_y$ is infinite. Let $\orb$ be the projective monodromy group of \eqref{gauss}.
\begin{enumerate}
\item If $\orb$ is discrete, $Z_y'=\cur$ for every $y\ne0$.
\item Otherwise the possible sets $Z_y'$ are exactly $\cur$ and the two closures in $X$ of the components of $X\setminus\cur$.
\end{enumerate}
The curve meets the real axis at $x_-<0<x_+<1$, with $x_+<|x_-|$. For $x_+<r<|x_-|$ the circle $|x|=r$ meets $\cur$ in precisely two conjugate points. At either endpoint radius it meets $\cur$ once, and otherwise it misses $\cur$. More generally, for every $t\in[0,1]$, the distance $|x-t|$ increases strictly along either arc from $x_+$ to $x_-$.
\end{thm}

Theorem~\ref{converse} gives the converse and classifies the common set throughout the open cube. In particular, on the upper wall $\tau=1+2m$ there is neither a nondegenerate spherical triangle nor a common curve.

\key{The printed criterion.}
In the 1902 edition of Riemann's 1858--59 lectures, the angles of a circular triangle lie in $(0,\pi)$. The bracketed clause
\textquotedblleft{}[Ist dann auch noch ihre Summe gr\"o\ss er als $\pi$,]\textquotedblright{}
adds the condition that their sum exceed $\pi$. The text then asserts that the figure can always be transferred to the sphere with great-circle sides and the same angles \cite[p.~81]{riemann}. The printed labels at $1$ and $\infty$ are interchanged here. The preface identifies bracketed additions as editorial and names W.~Wirtinger as the editor of this part of W.~von Bezold's notes \cite[pp.~V--VI]{riemann}. Wirtinger later said the notes leave uncertain whether Riemann explicitly called the spherical case special \cite[p.~130]{wirtinger}. We address the printed implication. See also Gray \cite[p.~59]{gray} and the book treatment \cite{graybook}.

For $(1/3,5/6,5/6)$ the sum is $2$, yet the side $s$ opposite the first angle would satisfy
\[
 \cos s=\frac{\cos(\pi/3)+\cos^2(5\pi/6)}{\sin^2(5\pi/6)}=5.
\]
The substitution $(\lambda,1-\mu,1-\nu)$ takes \eqref{range} to a simplex of volume $1/6$. Its three disjoint permutations by smallest angle occupy $1/2$ of the cube. Thus $3/5$ of the volume $5/6$ admitted by the sum test fails the spherical criterion.

Klein studied zeros on a real interval \cite{klein}. Van Vleck and Runckel count complex zeros on a cut plane \cite{van,runckel,dlmf}. Our question varies the branch and keeps the solution germ fixed. For the orthogonal circle see Kamp\'e de F\'eriet \cite[XXXIII]{kampe}. Ballas, Bowers, Casella and Ruffoni construct the two triangles on the same circles by supplementing two angles \cite[\S2.3, Fig.~7]{bbcr}. For projective structures with Fuchsian holonomy the inverse image of the invariant circle is called the real curve \cite[\S3]{cdf}. We identify this curve by the zeros of the entire solution space.

\section{Two triangles on the same circles}

Let $\alpha=\pi\lambda$, $B=\pi\mu$, $C=\pi\nu$. In the unit disk take the compact hyperbolic triangle $T$ with angles $\alpha,\pi-B,\pi-C$. These angles are positive with sum less than $\pi$ by \eqref{range}. Put the first vertex at the origin and the two adjacent edges on the rays of arguments $0,\alpha$. Let $P,P_*$ be the other two vertices, in that order. The third supporting circle is orthogonal to the unit circle $L$. Its equation on a ray at angle $\theta$ is
\[
 r^2-2b_\theta r+1=0,\qquad b_\theta=\Re(e^{-i\theta}d),
\]
where $d$ is its center. The third edge meets each ray of the sector exactly once inside the disk, by geodesic convexity and compactness. Hence $b_\theta>1$ and the two intersections have radii
$r_\pm=b_\theta\pm\sqrt{b_\theta^2-1}$ with $r_-<1<r_+$.

\begin{lem}\label{double}
The domain $D=\{re^{i\theta}:0<\theta<\alpha,\ 0<r<r_+(\theta)\}$ is a Schwarz triangle for \eqref{gauss}. Its projective monodromy is the even subgroup of the reflection group of $T$. The inverse image of $L$ in $X$ is a single real-analytic Jordan curve.
\end{lem}
\begin{proof}
Inversion $z\mapsto1/\bar z$ carries the near arc $PP_*$ to the far arc. It sends the interior of $T$ to the part of the sector beyond the far arc. The two angles of $D$ there are therefore supplementary to those at $P,P_*$, giving $B,C$. The angles at $0,1,\infty$ of the Schwarz map are $\pi(1-c),\pi(c-a-b),\pi(b-a)$. Schwarz's triangle theorem and uniqueness up to a M\"obius transformation give a quotient $S$ of two independent solutions mapping $\HH$ conformally onto $D$, with $S(0)=0$ and $S(1)$ on the positive ray \cite[Theorem 2.2.12]{beukers}. Reflection across sides continues the map. Loops give exactly the even products, since loops around the vertices give products of adjacent reflections. The supporting circles of $D$ and $T$ coincide.

Each reflection preserves $L$ and both its sides. Thus the condition $S(x)\in L$ is independent of continuation. In $D$ it cuts out the open unit arc from $1$ to $e^{i\alpha}$. Its inverse is a simple arc meeting $(0,1)$ and $(-\infty,0)$ orthogonally at its endpoints. There is no crossing on $(1,\infty)$. Reflection gives the conjugate arc below. At both joins $S$ is locally conformal by the nonvanishing Wronskian, so the joined curve is real analytic. The segment between the two real crossings contains $0$, and both $1$ and $\infty$ lie outside. On either complementary component the side of $L$ is constant, with $0$ on the disk side in the limiting sense.
\end{proof}

\begin{cor}\label{zero}
Under \eqref{range}, the branch $v=F(a,b;c;x)$ given by the Gauss series at zero has no zeros on $\C\setminus[1,\infty)$. Its all-branch accumulation set is $\cur$ in the discrete case and the closed exterior in $X$ otherwise.
\end{cor}
\begin{proof}
Condition \eqref{range} gives $-1<a<0$ and $0<b<c$. Euler's formula expresses $v$ as a positive multiple of
\[
 \int_0^1 t^{b-1}(1-t)^{c-b-1}(1-tx)^{-a}\,dt .
\]
For each nonreal $x$ the integrand stays in a sector of width at most $|a|\pi<\pi$, and for real $x<1$ it is positive. The integral cannot vanish.

Take $u=x^\lambda F(a+\lambda,b+\lambda;1+\lambda;x)$. Here $-1<a+\lambda<0$ and $0<b+\lambda<1+\lambda$, so the same argument applies to its Gauss factor. The quotient $Q=u/v$ takes the intervals $(0,1)$ and $(-\infty,0)$ into rays of arguments $0$ and $\alpha$ from above. Thus the M\"obius map carrying $Q$ to $S$ fixes $0$ and the other intersection $\infty$ of the supporting lines. It is a positive scaling. The target for $v=0$ is therefore $\infty$, in the exterior. The result follows from the orbit calculation below.
\end{proof}

\key{Why the labels matter.}
Take $(\lambda,\mu,\nu)=(5/6,1/3,5/6)$. Then $v=F(-1/2,1/3;1/6;x)$. Here $v(0)=1$, whereas Gauss's summation gives $v(1)<0$ because $\Gamma(-1/6)$ is the only negative gamma factor. Thus this choice of principal branch has a zero in $(0,1)$.

\begin{figure}[ht]
\centering
\includegraphics[width=.92\linewidth]{triangles.pdf}
\caption{The case $(1/3,5/6,5/6)$. Left, after rotating and rescaling, the green triangle generates the reflections and the outer triangle is the Schwarz image. Right, the inverse of the orange arc and its conjugate. The endpoints are approximately $-1.55912$ and $0.60924$.}
\label{fig}
\end{figure}

\section{Which zeros accumulate?}

Fix a fundamental pair $(u,v)$ with $S=[u:v]$. A solution $y=\xi_1u+\xi_2v$ determines a target $p=[-\xi_2:\xi_1]$. All targets occur. At an ordinary point the two solutions cannot vanish simultaneously. For any local choice of $S$ we therefore have
\begin{equation}\label{orbit}
 x\in Z_y \iff S(x)\in\orb p,\qquad
 x\in Z_y' \iff S(x)\in(\orb p)'.
\end{equation}
Indeed, the possible projective values at $x$ are precisely $\orb S(x)$. On a small neighborhood $S$ is a homeomorphism onto an open set, which proves the second equivalence even at poles.

\begin{lem}\label{limit}
Every orbit accumulates at every point of $L$. For a discrete group these are its only accumulation points. For a nondiscrete group its accumulation set is $L$ for a boundary target and the closure of the target's side otherwise.
\end{lem}
\begin{proof}
The reflected copies of $T$ cover the disk \cite[Theorem 2.3.4]{beukers}. One can see this by covering a neighborhood of each vertex with the two incident reflections and their iterates. Edge reflections handle the other boundary points. Compactness gives a fixed positive neighborhood of $T$ covered by copies, hence the same thickness around their union, which is therefore closed as well as open. A triangle and its reflection in a fixed side suffice for the even subgroup. Thus $\orb 0$ is within bounded hyperbolic distance of every disk point. In particular, for a fixed $c_*>0$ and every $z\in\D$ there is a $g\in\orb$ with
\[
 |z-g(0)|^2\le c_*(1-|z|^2)
\]
by the disk distance formula. Approaching $\xi\in L$ radially gives $g_j(0)\to\xi$.

Every orbit contains at least three points. Indeed the rotations about the three vertices have distinct centers and at least two have order greater than two, since the angles sum to less than $\pi$. If such a rotation $\mathcal R$ preserves a set of at most two points, $\mathcal R^2$ fixes it pointwise. The nonidentity rotation $\mathcal R^2$ has the same fixed points as $\mathcal R$, so $\mathcal R$ also fixes the set pointwise. The two rotations have disjoint fixed point sets on the sphere.

Fold exterior points into the disk by $z\mapsto1/\bar z$, including $\infty\mapsto0$. This commutes with the action and is injective on each orbit. Write $g(z)=u_0(z-a_0)/(1-\bar a_0 z)$, $|u_0|=1$. For $|z|\le1$,
\[
 |g(z)-g(0)|\,|z-a_0|\le 1-|g(0)|^2,
\]
since $|1-\bar a_0z|^2-|z-a_0|^2=(1-|a_0|^2)(1-|z|^2)$. Of three fixed distinct folded orbit points, at least two stay a fixed positive distance from the parameter $a_0$ of each $g_j$. Their images approach $\xi$, and at most one equals $\xi$ at each step. Unfolding proves accumulation.

A discrete subgroup acts properly in either open disk, so no other accumulation is possible. If $\orb$ is nondiscrete, its closure is the full group of disk automorphisms. Indeed, by the closed subgroup theorem its Lie algebra is nonzero. A proper one has dimension one or two, so the adjoint action preserves a line in $\mathfrak{sl}_2(\mathbb R)$, taking the orthogonal complement for the Killing form in dimension two. The eigendirections of a nonzero matrix on that line would give an invariant set of one or two points on the sphere. This is impossible. The full Lie algebra gives the full connected group. Its three orbits are the two open disks and $L$, proving the claim by density.
\end{proof}

Combining \eqref{orbit} and Lemma~\ref{limit} proves the accumulation assertions of Theorem~\ref{main}. This proves Corollary~\ref{zero} as well. In particular a boundary target realizes exactly the curve even in the nondiscrete case. Each $Z_y$ is countable by second countability, countability of the monodromy group and local injectivity. It is infinite since it has accumulation points.

\begin{thm}[Converse]\label{converse}
The set $\bigcap_{y\ne0}Z_y'$ is a Jordan curve if and only if $\tau>1+2m$. For $\tau\le1$ or $\tau=1+2m$ it is empty. For $1<\tau<1+2m$ it is $X$ if the projective monodromy is dense in the rotation group after spherical normalization, and empty otherwise.
\end{thm}
\begin{proof}
Put $m=\lambda$ by relabelling. The strict inequality is \eqref{range}, already treated. If $\tau<1$, take the Schwarz triangle in the hyperbolic disk \cite[Chapter~2]{beukers}. Reflection in its geodesic sides preserves the disk. Every continued value stays inside, so a target outside the disk gives a solution without zeros. If $\tau=1$, then $a=0$ and the constant solution suffices. If $\tau=1+2m$, then $a+\lambda=0$ and the second Frobenius solution reduces to $x^\lambda$. Every branch is nonzero on $X$.

In the remaining case \eqref{criterion} gives a spherical triangle. Use its great circles for reflection, so $H=\overline{\orb}$ is a closed subgroup of $\mathrm{SO}(3)$. If $H=\mathrm{SO}(3)$ every orbit is dense on the sphere, and \eqref{orbit} gives $Z_y'=X$ for every $y$. If $H$ is finite, each orbit has empty derived set. For $H$ proper and infinite, its Lie algebra is nonzero by compactness and the closed subgroup theorem. It has dimension one since $\mathfrak{so}(3)$ is $\mathbb R^3$ with the cross product and no plane is closed under that product. The adjoint action of $H$ preserves this line, so the two ends of the corresponding axis form an invariant pair. Either end gives a finite orbit, and \eqref{orbit} makes the common intersection empty. Neither $\varnothing$ nor $X$ is a Jordan curve.
\end{proof}

\section{The impossible side and the zero curve}

\key{An explicit equation.}
Keep the labelling \eqref{range} and the quotient $Q=u/v$ of Corollary~\ref{zero}. The spherical cosine rule assigns to the side joining the vertices over $0$ and $1$ the value
\[
 K=\frac{\cos C+\cos\alpha\cos B}{\sin\alpha\sin B}<-1.
\]
Indeed $B-\alpha>\pi-C$ implies $\cos(B-\alpha)<-\cos C$. The same trigonometric quotient occurs in the three-elliptic monodromy calculation of Ashok and Troost \cite[eqs.~(2.36)--(2.38)]{at}. Here $K<-1$, and the hyperbolic distance below uses $-K$. On the closed upper half-plane away from the punctures, using limits from above, we have
\begin{equation}\label{level}
 x\in\cur\quad\Longleftrightarrow\quad
 |Q(x)|=Q(1)\sqrt{\frac{K+1}{K-1}},\qquad
 Q(1)=\frac{\Gamma(1+\lambda)\Gamma(c-a)\Gamma(c-b)}
 {\Gamma(c)\Gamma(1-a)\Gamma(1-b)} .
\end{equation}
Reflection gives the lower half. At a pole the level condition is understood to fail.

To prove \eqref{level}, let $\delta$ be the hyperbolic distance from the origin to the near vertex $P$ on the positive ray. In $T$ the angles at $0,P$ are $\alpha,\pi-B$, and the opposite angle is $\pi-C$. The hyperbolic cosine law for angles gives $\cosh\delta=-K$. Hence
\[
 \rho=|P|=\tanh(\delta/2),\qquad
 \rho^2=\frac{\cosh\delta-1}{\cosh\delta+1}=\frac{K+1}{K-1}.
\]
Inversion sends $P$ to $S(1)=1/\rho$. Since $S$ is a positive multiple of $Q$, we have $S=Q/(\rho Q(1))$. The condition $|S|=1$ proves the level formula. Both Gauss factors have exponent difference $\mu>0$ at one. Dividing their values there \cite[Eq.~15.4.20]{dlmf} gives the stated gamma quotient.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
For $t>1$ put $\beta(t)=\arg S(t+i0)$ in $[0,\alpha]$. The far arc is a radial graph traversed from angle $0$ to angle $\alpha$. Hence $\beta$ increases continuously from $0$ to $\alpha$, and $d\sigma=d\beta/\pi$ has total mass $\lambda$. For $x\in\HH$ we have
\begin{equation}\label{log}
 \log S(x)=k+\lambda\log x-\int_1^\infty\log(1-x/t)\,d\sigma(t)
\end{equation}
for a real constant $k$, with principal logarithms. Indeed, the integral is holomorphic by locally uniform bounds. The imaginary parts on the two sides are bounded harmonic functions. On the negative axis their boundary values are $\alpha$, on $(0,1)$ they vanish, and at $s>1$ the integral term with its minus sign contributes $\pi\sigma((1,s))=\beta(s)$. Here bounded convergence applies to the arguments since $\sigma$ has no atoms. Uniqueness for bounded harmonic functions on the half-plane gives equality of imaginary parts. The holomorphic difference is a real constant.

For $x=re^{i\theta}$ the square $|1-x/t|^2=1-2(r/t)\cos\theta+(r/t)^2$ increases strictly with $\theta$ in $(0,\pi)$. Thus \eqref{log} makes $|S(re^{i\theta})|$ strictly decreasing there, and by continuity also on $[0,\pi]$ with upper boundary values. In particular $S$ extends continuously to every finite boundary point of $\HH$ by the Jordan boundary correspondence. Since $S(1)=1/\rho\ne0$, the case $r=1$ needs no evaluation of the integral at $x=1$. At most one point of the closed upper arc lies on each centered circle. The radius is therefore strictly monotone along that arc. At $r=x_+$ the value at $-r$ has modulus less than one, so $|x_-|>x_+$ by monotonic traversal of the negative ray. The intermediate value theorem and reflection give the stated counts.

Now interchange $1$ and $\infty$ by $w=x/(x-1)$. This preserves \eqref{range} and takes the upper arc to the lower arc of the new curve. It sends $x_+$ to the negative crossing and $x_-$ to the positive one. Thus as $x$ runs from $x_+$ to $x_-$, $|w|$ decreases strictly while $|x|$ increases strictly. Consequently $|x-1|=|x|/|w|$ increases strictly. For $0\le t\le1$ the identity
\[
 |x-t|^2=(1-t)|x|^2+t|x-1|^2-t(1-t)
\]
gives the assertion on both arcs.
\end{proof}

\key{The example in coordinates.}
With $(a,b,c)=(-1/2,1/3,2/3)$ the equation reads
\[
 x(1-x)y''+(2/3-5x/6)y'+y/6=0.
\]
Rotate and scale so that the rays have arguments $\pm\pi/6$ and the far arc is the right semicircle $|z-\sqrt3|=1$. Its endpoints $\sqrt3\pm i$ give angles $5\pi/6$ with the inward segments. Substitution on either ray gives $(r-1)(r-2)=0$. The orthogonal circle has radius $\sqrt2$ and the near triangle has angles $\pi/3,\pi/6,\pi/6$. These are submultiples of $\pi$, so its reflection tiling is discrete \cite[Theorem 2.3.6]{beukers}. In particular \emph{every} solution has exactly the curve in Figure~\ref{fig} as its accumulation set.

The putative cosine opposite $\alpha$ was $5$ in \S1. Opposite $C$ it is $K=-3$, so \eqref{level} becomes
\[
 \left|x^{1/3}\frac{F(-1/6,2/3;4/3;x)}{F(-1/2,1/3;2/3;x)}\right|=Q(1)/\sqrt2,
\]
since the outer vertex has radius $2$ and the invariant circle has radius $\sqrt2$. Here $Q(1)$ is finite and positive by the Euler integrals.

\section{Three-point reconstruction}\label{sec:recon}
The curve is given in the fixed coordinate $x$. All triples in a given region separate the punctures in the same way. Thompson classifies projective structures by the homotopy class of their real curves with the holonomy representation fixed \cite[Theorem~1.5]{thompson}. Gaiotto and Teschner ask how singularity lines classify real opers \cite[\S\S4.1--4.2]{gt}. Bonk, Junnila, Rohde and Wang study smooth Jordan curves passing through the marked points \cite[\S1]{bjrw}. Here the curve avoids the marked points and the local monodromy angles are unknown.

\key{Opening the sector.}
For the construction assume \eqref{range}. Put $U=\C\setminus[1,\infty)$ and let $\Omega$ be the bounded component of $\C\setminus\cur$. The real crossings give $0\in\Omega$ and $\overline\Omega\subset U$. On $\HH$ set
\[
 f(x)=\exp\bigl(\lambda^{-1}\log S(x)\bigr)=xg(x).
\]
The power opens the sector of angle $\pi\lambda$ into a half-plane. The boundary values on both real rays through zero in $U$ are real, positive on the right and negative on the left. Schwarz reflection extends $f$ through these intervals. At zero the Frobenius expansion $S(x)=c_0 x^\lambda(1+O(x))$, $c_0>0$, gives a removable singularity for $g$ and $g(0)>0$. Thus $g$ is holomorphic without zeros on $U$, $f$ is bounded there and $|f|=1$ on $\cur$. In fact $f$ maps $\Omega$ conformally onto $\D$, since the sector inside $L$ opens to the upper half-disk and reflection supplies the lower half.

\key{The observations.}
Return to the original labelling. Write
\[
 \{z,t\}=\frac{z'''}{z'}-\frac32\left(\frac{z''}{z'}\right)^2,\qquad
 A_0=\tfrac12(1-\lambda^2),\quad A_1=\tfrac12(1-\mu^2),\quad A_\infty=\tfrac12(1-\nu^2).
\]
For a regular $C^3$ local parametrization $z=z(t)$ of $\cur$, put
\begin{equation}\label{rows}
 V(t)=\Im\left[\left(\frac{z'}{z(z-1)}\right)^2
       \big(1-z,\ z,\ z(z-1)\big)\right],\qquad J(t)=-\Im\{z,t\}.
\end{equation}
The imaginary part is taken entrywise. Up to scale, each row requires only the position and tangent line.

\begin{thm}[Three-point reconstruction]\label{local}
Assume $\tau>1+2m$. Prescribe any three nonempty open arcs of $\cur$, possibly equal. One can choose one point on each arc so that the matrix with rows $V(t_i)$ is nonsingular. The nonsingular choices form an open dense subset of the product of the arcs. More generally, one can choose a nonsingular triple from any three prescribed infinite subsets of $\cur$, one point from each. For every such choice the system
\begin{equation}\label{system}
 V(t_i)(A_0,A_1,A_\infty)^{\mathsf T}=J(t_i),\qquad i=1,2,3,
\end{equation}
recovers the three labelled exponent differences by taking the positive square roots of $1-2A_0,1-2A_1,1-2A_\infty$. Each observation requires the position and derivatives through order three. In arclength it suffices to know the position, tangent line and derivative of signed curvature.
\end{thm}

\begin{proof}
\key{One equation at each point.}
Write \eqref{gauss} as $y''+p y'+r y=0$. For a local Schwarz quotient $S$ with denominator $v$, the Wronskian gives $S''/S'=-p-2v'/v$. Differentiating and using the equation for $v$ gives
\begin{equation}\label{potential}
 \{S,x\}=2r-p'-p^2/2
   =\frac{A_0(1-x)+A_1x+A_\infty x(x-1)}{x^2(x-1)^2}.
\end{equation}
Here $p=(1-\lambda)/x+(1-\mu)/(x-1)$ and $r=ab/[x(x-1)]$. Choose the quotient locally so that $w=S\circ z$ has unit modulus. The denominator is nonzero there. Differentiating $|w|^2=1$ gives $\Re(w'/w)=0$. Thus $\ell =w'/w$, $\ell '$ and $\ell ''$ are purely imaginary, and $\ell \ne0$. Direct substitution gives
\[
 \{w,t\}=\frac{\ell ''}{\ell }-\frac32\left(\frac{\ell '}\ell \right)^2-\frac{\ell ^2}{2}\in\mathbb R.
\]
Taking imaginary parts in
\[
 \{S\circ z,t\}=\{S,z\}(z')^2+\{z,t\}
\]
gives \eqref{system}. The same chain rule shows that a regular real change of parameter multiplies both sides by the square of its speed in the old parameter. In arclength, $z''/z'=i\kappa$ gives $J=-d\kappa/ds$ for signed curvature $\kappa$. Both the tangent square and this derivative are unchanged by reversal. This one-point relation is the circle case of the curvature transformation law in \cite[eq.~(1.2)]{cp}. See also \cite[\S3]{mm} for the reparametrization law.

\key{Why every infinite subset gives full rank.}
Suppose a nonzero real triple $(u_0,u_1,u_\infty)$ annihilates all rows on an infinite subset. Put
\[
 P_u(x)=u_0(1-x)+u_1x+u_\infty x(x-1),\qquad
 q(x)=P_u(x)/[x^2(x-1)^2].
\]
Then $q(z)(z')^2$ is real at these points. Its imaginary part is real analytic in a regular analytic chart. Compactness gives a limit point, so the identity theorem gives reality on an arc and hence along the connected curve. The condition is independent of the regular parameter. Pullback of $q(x)\,dx^2$ by $1-x$ or $1/x$ interchanges $u_0$ with $u_1$ or $u_\infty$, respectively. We may therefore place the smallest difference at zero and a largest one at one. Then \eqref{range} gives $1<2\mu<2$.

Write $F_0=v$ and $F_1=x^{-\lambda}u$ for the two Gauss factors of Corollary~\ref{zero}. Abel's identity gives $u'v-uv'=\lambda x^{\lambda-1}(1-x)^{\mu-1}$, with the constant fixed by $F_0(0)=F_1(0)=1$. Differentiating $u/v=\mathrm{const.}\, f^\lambda$ on $(0,1)$ and continuing analytically gives
\[
 (1-x)f'(x)F_0(x)F_1(x)=g(x)(1-x)^\mu\qquad(x\in U).
\]
The right side never vanishes. Thus the following square extends holomorphically and without zeros across $0$ and throughout $U$. We obtain
\begin{equation}\label{clear}
 \mathcal W(x)=\left(x(x-1)\frac{f'(x)}{f(x)}\right)^2
      =\frac{(1-x)^{2\mu}}{[F_0(x)F_1(x)]^2}.
\end{equation}
Here $xf'/f=f'/g$ at the removable point. Both factors have finite positive limits at one by Euler's integrals and dominated convergence, since the powers $-a$ and $-a-\lambda$ are positive. Hence
\begin{equation}\label{order}
 \mathcal W(1-t)\sim c_1 t^{2\mu}\quad(t\downarrow0),\qquad c_1>0 .
\end{equation}

The function $P_u/\mathcal W$ is holomorphic on $U$. On $\cur$ it equals
\[
 \frac{q(z)(z')^2}{\big((f\circ z)'/(f\circ z)\big)^2}.
\]
The numerator is real and the denominator strictly negative because $f'\ne0$ and $|f|=1$ along the curve. The imaginary part vanishes on $\partial\Omega$, hence on $\Omega$ by the maximum principle. The quotient is constant there and therefore throughout $U$.

Write $P_u=k_1\mathcal W$. If $k_1\ne0$, then \eqref{order} forces $P_u(1)=P_u'(1)=0$ since $2\mu>1$. But then $P_u(1-t)=O(t^2)$, contradicting $2\mu<2$. Thus $P_u=0$. Evaluation at zero and one and comparison of the quadratic coefficient give $u_0=u_1=u_\infty=0$, a contradiction.

\key{Selecting the points.}
Choose a nonzero row from the first set, a row outside its span from the second, and a row outside their plane from the third. The points are distinct because a change of parameter only rescales a row. The same argument in every product of smaller arcs proves density. Continuity gives openness. Solving \eqref{system} and taking positive square roots recovers the labelled triple.
\end{proof}

\begin{cor}[Global rigidity]\label{inverse}
Fix the marked sphere $(\PP(\C),0,1,\infty)$. In the three open regions where the common accumulation set is a Jordan curve, that curve determines the ordered triple $(\lambda,\mu,\nu)$. No such curve is a circle. Curves belonging to distinct triples in these regions have only finitely many points in common.
\end{cor}
\begin{proof}
If two curves meet infinitely often, compactness gives a common limit point. Choose axes making neither tangent vertical there. The two real-analytic graphs agree by the identity theorem. Repeating the argument at each endpoint of a common arc gives equality of the connected closed curves. Choose three points as in Theorem~\ref{local} and use the same arclength charts for both curves. The rows and right sides of \eqref{system} agree, so the labelled triples coincide.

On a circle the curvature is constant, hence $J=0$ in arclength. The nonsingular system forces $A_0=A_1=A_\infty=0$, giving $\lambda=\mu=\nu=1$, outside the allowed range.
\end{proof}

\key{Exceptional samples.}
At a real crossing the tangent is vertical, so the row vanishes. Conjugate points give proportional rows by reflection. Thus three arbitrary distinct points need not work. The determinant can be tested from positions and tangent lines alone. The inverse can be poorly conditioned on small arcs. In the example $(0.30,0.74,0.88)$, sampling at $t=0.4-h,0.4,0.4+h$ with $t=\arg S/(\pi\lambda)$ and differentiating in $\arg S$, the infinity-norm condition number rose from about $714$ at $h=10^{-1}$ to about $6.1\cdot10^{16}$ at $h=10^{-8}$. The archive gives the calculation. The theorem concerns exact derivatives.

\key{Numerical checks.}
We tested seven triples with all six labellings and independent changes of parameter at the sample points. With 80 decimal digits of working precision the largest observed absolute error in the normalized angles was below $1.4\cdot10^{-53}$. A separate calculation estimated the derivatives from nine nearby positions at each sample point. For the example above the largest error fell from about $2.4\cdot10^{-5}$ to $2.3\cdot10^{-29}$ as the sampling step fell from $10^{-2}$ to $10^{-6}$. These computations use synthetic, high-precision data. They give no accuracy guarantee for measurements from a drawing.

\key{Formal verification.}
Lean~4 verifies the normalized reconstruction in Theorem~\ref{local} given the opened map with its real-axis normalization, a solution pair on $(0,1)$, holomorphic Gauss factors with positive endpoint limits and a regular analytic parametrization of the unit level boundary. The proof constructs local quotients, derives the observation equation and proves full rank, selection and recovery. It also checks the arclength formula and open density in parameter space. The construction of these data from the Gauss equation, Euler's integral, the global Jordan curve argument and the monodromy classification remain paper proofs. The separate archive gives the precise hypotheses, an alternative algebraic proof of full rank and a direct global reconstruction.

\par\medskip\noindent\begin{minipage}{\linewidth}
{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}
\end{minipage}
\begingroup
\setlength{\parskip}{0pt}

\endgroup
\end{document}